\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm{i}}

\newcommand{\ph}{\operatorname{ph}}
\newcommand{\e}[1]{e^{\ii(#1)}}
\newcommand{\dd}{\mathrm{d}}
\allowdisplaybreaks[1]
\calclayout
\title[Optimal Gabor windows on odd squares]{Optimal Gabor windows and the failure of\\ the finite Balian--Low minimization conjecture}
\author{Abhinav Nigam}
\hypersetup{pdftitle={Optimal Gabor windows and the failure of the finite Balian--Low minimization conjecture},pdfauthor={Abhinav Nigam}}
\email{\href{mailto:abhinav.nigam.902@gmail.com}{abhinav.nigam.902@gmail.com}}
\date{}
\subjclass[2020]{Primary 42C15, Secondary 42A38}
\keywords{Finite Balian--Low conjecture, finite Hermite windows, optimal finite Gabor windows, Zak transform, time-frequency localization, sharp stability}
\begin{document}
\begin{abstract}
We disprove the exact minimization claim in Bowman's formulation
of the finite Balian--Low conjecture. For every odd $d\ge5$, the
projected Hermite window fails even to be a local minimizer in
dimension $N=d^2$. Among generators of orthonormal Gabor bases
on the square lattice, we characterize the unique window, up to
phase, minimizing the sum of squared first differences in time and
frequency. We establish sharp quantitative stability estimates.
The projected window is asymptotically optimal in relative error,
yet its excess energy multiplied by $N$ converges to a constant
between $0.06291980688$ and $0.06291980691$. For every $r>0$,
the largest reduction in this scaled energy within distance $r/d$
of the projection is smallest in dimension $25$ alone. We obtain
the first asymptotic correction to the sharp constant bounding
squared distance to the minimizing orbit in terms of scaled excess
energy. For all sufficiently large odd $d$, exactly four phase
classes attain this constant, each moving the winding to a
neighboring face.
\end{abstract}
\maketitle
\section{Introduction}

How well can one localize a vector in time and frequency if
its translates and modulations must form an orthonormal basis?
Without the constraint one takes a ground state. Projecting it
to the nearest generator keeps its Zak phases but removes the
weights that balance the forces between them.

For $N=d^2$ use counting measure on $\Z/N\Z$ and set
\[
 (Tf)_j=f_{j+1},\qquad (Mf)_j=\e{2\pi j/N}f_j,\qquad
 (F_\pm f)_k=\frac1d\sum_j \e{\pm 2\pi jk/N}f_j.
\]
Call $f$ admissible if $\{T^{kd}M^{ld}f:0\le k,l<d\}$ is an orthonormal
basis. With $D=T-I$, set
\begin{equation}\label{cost}
 E(f)=\|Df\|^2+\|DF_-f\|^2,\qquad A_d(f)=N E(f).
\end{equation}
Let $g$ be the positive unit minimizer of $E$ on the full unit sphere.
For $0\le m,n<d$ define
\begin{equation}\label{zak}
 Zf(m,n)=\frac1{\sqrt d}\sum_{b=0}^{d-1}f_{m+db}\e{-2\pi bn/d},
 \quad \ph(z)=z/|z|\quad(z\ne0).
\end{equation}
If $Zg$ has no zeros, the nearest admissible window to $g$ is
the projected Hermite window $p$ given by $dZp=\ph(Zg)$. Bowman
\cite[Conjecture~3.6(ii), (3.7)]{B} conjectures that for odd $d$
this projection exists and minimizes $E$.
For every odd $d\ge5$ it exists but fails even to be a local minimum.

Arbitrarily small improvements preserve reality,
both Fourier symmetries and the first sample.

Write $a_d$ for the minimum of $A_d$ over admissible windows.
Park \cite[Theorem~1.1]{P} proves $A_d(p)/a_d\to1$ through odd
sides. This is consistent with strict descent since $a_d$ grows
like $2\pi\log d$ while the loss tends to a constant.

\subsection{The finite Balian--Low conjecture}
In Park's account \cite[p.~2]{P} of Conjecture~V.2 of Lammers
and Stampe \cite{LS}, the question for odd $d$ is whether the
Hermite ground state has a nonvanishing Zak transform and its
phase projection minimizes the energy. The precise wording and
any further qualifications of the printed V.2(2) remain unverified
here. We disprove the exact minimization claim in Bowman's
formulation, for which he reports numerical support \cite[p.~41]{B}.

With output index $m+dn$, \eqref{zak} gives $Z=F_{d,-}\otimes I_d$
for the unitary short transform $F_{d,-}$. Bowman's objective in
(3.7) is $E$ with $|Zf|^2=1/N$, and his factor $N$ gives $A_d$
\cite[pp.~24--28, 46--47]{B}. Take the shift labels modulo $d$
since longer lists repeat atoms. A global phase on $g$ multiplies
$p$ by the same phase. Reversing the Fourier sign reverses frequency
indices, leaving the difference norm unchanged.
Park's $Z_N f(-n,m)$ equals $Zf(m,n)$ \cite[(2.1)]{P}.

My preliminary manuscript, released on GitHub as v1.0.0 on
27 December 2026 (UTC), presented symmetry-preserving descent
for every odd $d\ge5$ \cite[\S\S1, 3, 7]{N}, a classification
of minimizers and a proposed limiting gap \cite[\S\S4--6]{N}.
The accompanying Lean proof treated only a one-site change at
$d=5$ (dimension $25$). Public access was interrupted shortly
after release and restored on 29 December.

Kim's GitHub v1.0.0 of 29 December 2026 (UTC) gives a different
proof of noncriticality, quantitative phase estimates, a uniform
scaled saving of $1/25$ and a lower limit of at least $.0629198067247$
for the scaled gap \cite[Theorems A--D]{K}. We use his phase
estimates and finite table in Section~\ref{sec:profile}.

My \href{https://hexagonmath.org/abs/2612.11557v1}{Hexagon v1}
of 29 December 2026 (UTC), \emph{Optimal finite Gabor windows and
sharp stability on odd squares}, included the sharp stability
and radius theorems. This revision reconstructs the limiting
argument, treats near equality in stability and compares Kim's
side-five array with the minimum.

\subsection{The minimizing window}
We begin with a proof of descent in dimension $25$ requiring no
numerical eigenvector. In this dimension the symmetry-preserving
perturbations near $p$ have only one free angle.
\begin{samepage}
\begin{theorem}\label{local}
Let $d=5$. Every entry of $Zg$ is nonzero. Let $s$ equal $1$ on the
quarter-turn orbit of $(1,2)$ modulo five, $-1$ on its reflection
in $n=0$, and zero elsewhere. Define
\[
 Zw_t(m,n)=Zp(m,n)\frac{1+\ii t s(m,n)}{1-\ii t s(m,n)}.
\]
For all real $t$, the windows $p,w_t$ are real and admissible,
with $F_\pm p=p$, $F_\pm w_t=w_t$ and $(w_t)_0=p_0=1/\sqrt5$.
We have
\begin{equation}\label{gain}
 25\|w_t-p\|^2=\frac{32t^2}{1+t^2}\quad(t\in\mathbb R),\qquad
 A_5(p)-A_5(w_t)>2t\quad(0<t\le 1/100).
\end{equation}
In particular $p$ is not a local minimum, even with these symmetries
and the initial sample prescribed.
\end{theorem}
\end{samepage}

Put $\alpha=\pi/25$. Let $p(u)$ add $(u-\varphi)s$ to the Zak
phases of $p$, where $\varphi=\arg Zp(1,2)$. Thus
$w_t=p(\varphi+2\arctan t)$. The same circle contains the solution of the full complex problem.

\begin{samepage}
\begin{theorem}\label{minimum}
For odd $d\ge5$ the minimum $a_d$ of $A_d$ over all admissible
windows is attained by a unique window $w$ up to constant phase.
Its transported phase differences are the solution of
\eqref{convex}. Integrating from $dZw(0,0)=1$ and applying $Z^{-1}$
to $Zw$ gives a real minimizer with $F_\pm w=w$. For $d=5$ we have $w=p(u_*)$,
where $u_*$ is the unique root in $(\alpha,2\alpha)$ of
\[
 \sin(4\alpha-u)+\sin(3\alpha-u)=\sin u+\sin(2u+2\alpha).
\]
\end{theorem}

\end{samepage}
\subsection{Sharp stability}
How much can a small excess in energy change the window?
We revisit \cite[\S\S4--5]{N} to obtain a uniform comparison near
the minimum. Write
\[
 \rho(f,w)=\min_{|\xi|=1}\|f-\xi w\|,\qquad
 K_d=\sup_{\rho(f,w)>0}\frac{\rho(f,w)^2}{A_d(f)-a_d},
\]
where $f$ ranges over admissible windows.

\begin{theorem}\label{sharp}
For odd $d\ge5$, $K_d$ is finite. As $d$ tends to infinity through
odd integers,
\begin{equation}\label{asym}
 K_d=\frac{a_d}{8\pi^2}
 +\frac{1}{4\pi^2 a_d}
 \sum_{k\in\Z^2\setminus\{0\}} |k|^{-4}+O(a_d^{-2}).
\end{equation}
For all sufficiently large such $d$, exactly four phase classes
attain $K_d$. They form one Fourier orbit, with the winding on
the four faces adjacent to the central face, one class per face.
\end{theorem}

The finite Balian--Low theorem \cite[Theorem~1.1]{NO} gives
logarithmic growth of $a_d$. More precisely Park proves
$2\pi\log d-7\pi\log\log d-O(1)\le a_d\le A_d(p)=2\pi\log d+O(1)$
for large odd $d$ \cite[Theorem~1.1]{P}. Thus the best coefficient in
$A_d(f)-a_d\ge K_d^{-1}\rho(f,w)^2$ is asymptotic to $4\pi/\log d$.
The local curvature near the minimizer alone would allow a
coefficient bounded away from zero. The loss comes from moving
the winding.

\subsection{How much can one save?}
At fixed $d$ define the best saving within distance $r/d$ of the
projected window by
\[
 B_d(r)=\max\{ A_d(p)-A_d(f): f\ \text{admissible},\ d\|f-p\|\le r\}.
\]
This scaling measures the Euclidean distance between the two arrays
of unit phases. Combining the one-angle argument with local phase
estimates from \cite{K} gives sharp bounds at every radius.

\begin{theorem}\label{profile}
For every $r>0$, the minimum of $B_d(r)$ over odd $d\ge5$ occurs
only at five. Its value is given by \eqref{value} below, attained on
the circle $p(u)$. For each odd $d\ge5$, $p$ fails to be a local
minimum. Both conclusions hold also for real Fourier-fixed
competitors agreeing with $p$ at zero. In particular the sharp
uniform lower bound for the scaled gap $A_d(p)-a_d$ is $A_5(p)-A_5(p(u_*))$,
which lies in $(.0400737,.040074)$.
\end{theorem}

The reason is a strict separation of initial slopes. The best edit
at five varies one angle until the distance budget is exhausted
or the minimum is reached. On every larger odd grid the same
eight-site edit starts fast enough to beat that saving throughout
this range.

\begin{theorem}\label{gap}
Along odd sides $d\to\infty$,
\[
 A_d(p)-a_d\longrightarrow\Gamma,\qquad
 .06291980688<\Gamma<.06291980691 .
\]
The limit is the supremum of the gains from finitely supported
phase changes to a single lattice vortex, as in \eqref{infgain}.
In particular $a_d=2\pi\log d+O(1)$.
\end{theorem}

Theorem~\ref{gap} answers Kim's questions about the scaled gap
\cite[v1.0.1, \S9, item 1]{K}. It is bounded, converges and has
the variational value \eqref{infgain} in the limit. The proof uses
Park's transfer estimate and the unrestricted minimum, independently
of Kim's quantitative estimates.

\subsection{Plan of the proof}
Section~\ref{sec:core} treats dimension $25$.
In Zak coordinates each edge has a phase difference corrected by
a known transport factor. The winding numbers around the faces
sum to one. Sections~\ref{sec:flow} and~\ref{sec:comparison} show
that near the minimum this winding is concentrated on one face.
Fixing it gives uniform quadratic control. Section~\ref{sec:profile}
computes $B_5(r)$ and compares the sides. Moving the winding is
cheap because the resulting errors in two periods can be spread
over the grid. Section~\ref{sec:shifts} singles out the four
neighboring faces. Section~\ref{sec:res} computes the effect of
a small phase adjustment there by a scalar equation for $K_d$
to every order in $1/a_d$. Section~\ref{sec:limit} returns to
\cite[\S6]{N}. It identifies the additive loss by removing the
common long-range part of two divergent energies.

\subsection{Methodology and AI use}\label{methods}
I directed the research and set verification goals. I used
OpenAI Codex throughout, with GPT-6.3 Astra for the original
manuscript. AI systems developed the counterexample and theorems,
constructed and critiqued proofs, wrote and ran code, produced
the Lean formalizations, searched the literature and drafted and
revised the manuscript, including the references and figure.
These checks do not constitute independent human review.

\subsubsection*{Software and data access}
In Lean~4.37.1, \texttt{Window.strictDescent} \cite{L}
verifies the later eight-site result (Theorem~\ref{local}),
including \eqref{gain}. Comparator matched the statement and
reported six successful kernel checks. This does not certify
the derivative argument, Theorems~\ref{minimum}--\ref{gap} or
historical attribution. Kim's data and verification code for
Section~\ref{sec:profile} are in \cite{K}. The enclosure in
Theorem~\ref{gap} uses integer checks on NumPy and SciPy trials
in \cite[{\normalfont\texttt{math/gap.py}}]{N}. Auxiliary checks
used Python rational arithmetic and a separate C++/FFTW trial.

\section{A single angle in dimension 25}\label{sec:core}
\subsection{The finite oscillator}
On the full unit sphere the minimum of $E$ is the lowest eigenvalue
$\lambda$ of the matrix
\begin{equation}\label{osc}
 (Hf)_j=(4-2\cos(2\pi j/N))f_j-f_{j-1}-f_{j+1}.
\end{equation}
Indeed $F_-^*D^*DF_-$ is multiplication by $4\sin^2(\pi j/N)$.
Write $g$ for the positive unit ground vector. For $N>1$, replacing
a minimizer by its absolute value cannot increase $E$.

A zero of a
nonnegative ground vector forces its neighbors to vanish by \eqref{osc}.
Two positive ground vectors are proportional by subtracting the largest
possible multiple of one from the other. Equality in the absolute-value
comparison forces all phases to agree. This proves simplicity.
The energy is Fourier invariant since $F_\pm^2$ is reversal.
Thus $F_\pm g=g$, the scalar being fixed by positivity at zero.
In particular $g$ is even.

\subsection{Phase coordinates}
Put $\omega=2\pi/N$ and $v=dZf$. Parseval on each residue class
gives unitarity of $Z$ and
\[
 f_{m+db}=d^{-3/2}\sum_n v(m,n)\e{2\pi bn/d}.
\]
The transformed atoms are $Zf$ times the characters
$\e{2\pi(kn+lm)/d}$. Their Gram matrix is the identity precisely
when the unnormalized Fourier coefficients of $|Zf|^2$ are one at
zero and zero elsewhere. Thus admissibility is equivalent to $|v|=1$.
There are $N$ orthonormal vectors, so they span. The nearest-window
claim follows by projection onto each circle separately.

Extend $v$ by $v(m+d,n)=\e{2\pi n/d}v(m,n)$ and
$v(m,n+d)=v(m,n)$. For any $f$,
\begin{align}
 A_d(f)&=\sum_{m,n}\bigl(|v(m+1,n)-v(m,n)|^2\notag\\
 &\hspace{37mm}+|v(m,n+1)-\e{\omega m}v(m,n)|^2\bigr),\label{edges}\\
 ZF_+f(m,n)&=\e{\omega mn}Zf(n,-m),\qquad
 Z\bar f(m,n)=\overline{Zf(m,-n)}.\label{transport}
\end{align}
The first term in \eqref{edges} comes from $T-I$. The second follows from
\[
 Z(M^{-1}f)(m,n)=\e{-\omega m}Zf(m,n+1),\qquad
 \|(M^{-1}-I)f\|=\|DF_-f\|.
\]
For \eqref{transport}, the sum over $b$ in $ZF_+f$ selects exactly
the indices congruent to $n$ modulo $d$.

Assume for now that $Zg$ has no zeros. Then $p$ inherits reality and Fourier invariance
from \eqref{transport}. Its phases on both axes are one by positivity
and $F_+g=g$. Hence $p_0=1/\sqrt d$. A unimodular ratio $x=Zf/Zp$
gives a real, Fourier-fixed window precisely when
\begin{equation}\label{ratios}
 x(n,-m)=x(m,n),\qquad x(m,-n)=\overline{x(m,n)} .
\end{equation}
Indeed reality makes $F_-f=\overline{F_+f}$. The multiplier in
\eqref{transport} cancels only after taking the ratio.

Now let $d=5$ and use centered representatives. On the axes and
diagonals, reflection stays in the same rotation orbit, so the ratio
is a sign. These signs are $+1$ on the component through $p$.
The eight remaining sites form two rotation orbits interchanged
by reflection. Any phase on the first and its conjugate on the
second satisfy \eqref{ratios}. Thus this component is a circle.
The ratio has the form $x(m,n)=\e{\beta s(m,n)}$. With rows $m$
and columns $n$ ordered as $0,1,2,-2,-1$, its signs are
\begin{equation}\label{mask}
 s=\begin{pmatrix}
 0&0&0&0&0\\0&0&1&-1&0\\0&-1&0&0&1\\0&1&0&0&-1\\0&0&-1&1&0
 \end{pmatrix}.
\end{equation}
A rotation of the entry at $(1,2)$ determines all seven other changes.

\subsection{Using a diagonal phase to locate the free angle}
Put $\alpha=\pi/25$, $a_j=4-2\cos(2j\alpha)$ and $r_j=g_j/g_{j-1}$.
By evenness and \eqref{osc},
\[
 r_{13}=1,\qquad r_{j+1}=a_j-\lambda-1/r_j\quad(1\le j\le12),
 \qquad r_1=1-\lambda/2.
\]
If $\lambda\ge3/8$ then $r_1\le13/16$,
$r_2<2.1-3/8-16/13<1/2$ and $r_3<2.3-3/8-2<0$,
a contradiction. For $5\le j\le12$ we have
$a_j\ge a_5=(9-\sqrt5)/2>27/8$, so
$r_j=1/(a_j-\lambda-r_{j+1})<1/(3-r_{j+1})$
as we work backwards from $r_{13}=1$. Thus
\[
 r_{12}<1/2,\qquad r_{11}<2/5,\qquad
 r_j<5/13\quad(5\le j\le10).
\]
Also $r_4<1$ since $a_4>2$. Hence $g_6<.15g_4$ and $g_7<.06g_4$.

Let $C_j+\ii S_j=\e{2\pi j/5}$ and $z_{mn}=\sqrt5\,Zg(m,n)$.
For $m=1,2$ put
\[
 P_m=g_{5-m}-g_{5+m},\qquad Q_m=g_{10-m}-g_{10+m}.
\]
Then $P_m>.85g_{5-m}$ and $0<Q_m<.06g_{5-m}$.
Pairing terms in \eqref{zak} gives
\[
 \Im z_{m1}=S_1P_m+S_2Q_m,\qquad
 \Im z_{m2}=S_2P_m-S_1Q_m .
\]
Both are positive since $S_1>.95$ and $.58<S_2<.59$.
On the axes $Zg$ is positive by $g>0$ and \eqref{transport}.
Reflection and rotation now give nonvanishing everywhere.
On the diagonal, $z_{mm}=\e{2m^2\alpha}\overline{z_{mm}}$,
so positivity of the imaginary parts selects the arguments
$\alpha$ and $4\alpha$ for $m=1,2$.

In particular, we can eliminate the common summand $g_1$ by
subtracting real parts. With $P=P_1$,
\begin{align*}
 \Re z_{12}
 &=\cot\alpha\,\Im z_{11}-(C_1-C_2)(g_4+g_6-g_9-g_{11})\\
 &>\bigl(7.85\cdot.95-1.12\cdot1.15/.85\bigr)P>5.9P.
\end{align*}
Here $C_1-C_2=\sqrt5/2$ and $\cot\alpha>7.85$.
Since $\Im z_{12}<.59P$, the desired angle satisfies
\[
 0<\varphi=\arg z_{12}<\tan\varphi<.1 .
\]
All decimals stand for rationals. The bounds above follow from
$3.14<\pi<22/7$, $\cos x\ge1-x^2/2$, $\sin x\le x$ for $x\ge0$, and $C_j=(-1+(-1)^{j+1}\sqrt5)/4$ for $j=1,2$.

\subsection{The derivative}
Write $p(u)$ for the window on this circle with phase $u$ at
$(1,2)$, so $p=p(\varphi)$. The phases of $5Zp(u)$ at
$(1,1),(1,2),(2,1),(2,2)$ are
\[
             \alpha,\quad u,\quad 4\alpha-u,\quad4\alpha .
\]
Here \eqref{transport} gives the third phase from the second.
Negating either coordinate conjugates the phase in centered coordinates.

In \eqref{edges} the four neighbors at $(1,2)$, transported to that
site and divided by its phase factor, have arguments
\[
 -u,\qquad4\alpha-u,\qquad3\alpha-u,\qquad-2u-2\alpha .
\]
For the last term the neighbor at $(1,3)\equiv(1,-2)$ has phase
$-u$ and transport subtracts $2\alpha$. The sum of the sines is
\begin{equation}\label{torque}
 J(u)=-\sin u+\sin(4\alpha-u)+\sin(3\alpha-u)-\sin(2u+2\alpha).
\end{equation}
This is where projection matters. Varying just this phase in
$5Zg$ preserves the norm. Since $g$ minimizes energy on the
unit sphere, the corresponding derivative vanishes. Each incident edge contributes $-2$ times the sine of
its displayed argument at $u=\varphi$ times the product of the
two endpoint moduli. Projection replaces all these products by one.

Thus the partial derivative of $A_5$ at this site for $p(u)$ is
$-2J(u)$. In fact the entire gradient in phase coordinates is
$-2J(u)s$.

Indeed, $F_+$ and conjugation preserve $E$ and fix~$p(u)$.
By \eqref{transport} phase increments therefore transform by
quarter-turns and signed reflection. The gradient is invariant under
these orthogonal actions, forcing zero on the axes and diagonals
and determining the other seven entries. Pairing with $s$ gives
\begin{equation}\label{derivative}
 \frac{\dd}{\dd u} A_5(p(u))=-16J(u).
\end{equation}
On $[0,2\alpha]$ the cosines in $-J'$ are positive, so $J$ decreases.
Since $.125<\alpha<.126$,
\[
 J(.1)>-.1+\sin(.4)+\sin(.275)-\sin(.452)
 >-.1+.389+.271-.44=.12
\]
by the cubic and quintic Taylor bounds for sine. Thus $s$ points
along steepest descent at $p$ even among all complex admissible
windows, since the signal norm on phase tangents is the Euclidean
norm divided by five.

\begin{proof}[Proof of Theorem~\ref{local}]
For every real $t$ the prescribed ratio is unimodular, satisfies
\eqref{ratios} and leaves the row $m=0$ unchanged. Thus $w_t$ has
all the asserted symmetries and the same value at zero as $p$. The eight sites give the distance in
\eqref{gain} by unitarity, since the squared chord is $4t^2/(1+t^2)$.
For $0<t\le 1/100$ put $\beta=2\arctan t$, so $1.99t\le\beta\le 2t$ and
$w_t=p(\varphi+\beta)$. In particular $J(\varphi)>J(.1)>.12$.
Using $|J'|\le5$ in \eqref{derivative} gives
\[
 A_5(p)-A_5(w_t)\ge16\beta\bigl(J(\varphi)-5\beta/2\bigr)>2t .
\]
As $t\downarrow0$ the distances in \eqref{gain} are positive and tend to zero.
Every neighborhood of $p$ thus contains an improving window
with the prescribed symmetries. This also rules out a global
minimum at $p$ over all complex admissible generators.
\end{proof}

Finally $J(2\alpha)=\sin\alpha-\sin(6\alpha)<0$ and
\[
 J(\alpha)=2\sin(\alpha/2)
 [\cos(3\alpha/2)-\cos(7\alpha/2)]>0 .
\]
Thus $u_*$ exists and is unique on the stated interval. To prove
that it solves the original minimization problem we must also
exclude windows outside the circle.

\section{The unrestricted minimum on odd squares}\label{sec:flow}

The circle calculation identifies a stationary angle, but a
competitor may vary all the phases independently. We now turn to
that larger problem. Each edge in \eqref{edges} contributes
$F(t)=2(1-\cos t)$, where $t$ is its phase difference after
transport.
Extend its restriction to $[-\pi/2,\pi/2]$ to a strictly convex function
$F_c$ by setting $F_c(t)=2+2u+u^2$ for $u=|t|-\pi/2>0$.
Write $C$ for counterclockwise circulation on the faces of the
periodic square grid. A real field assigns a number to each directed
edge with opposite values on reversal. Costs count edges once.

For $d=2h+1\ge5$ and $b=(h,h)$ in lower left face coordinates,
let $z$ solve
\begin{equation}\label{convex}
 \min\sum_e F_c(z_e),\qquad Cz=2\pi\mathbf1_b-\omega\mathbf1 .
\end{equation}

Two difficulties separate \eqref{convex} from the original
minimization. The phases must close around both cycles of the grid,
and $F$ loses convexity beyond $\pi/2$. We temporarily drop the
two period conditions. This allows us to reduce to a single charge
without increasing any absolute edge angle (Lemma~\ref{cut}).
A second variation bounds the four large angles around this charge.
On each of these edges a possible loss of convexity is controlled
by the three other edges of the neighboring square
(Figure~\ref{paths}).

The reduction need not preserve the periods or even the signs of
the angles. In Section~\ref{sec:restore} we use the comparison to
show that the original field itself has only one charge near the
minimum. Only then do we impose the periods on that field.

\subsection{Fields and periods}
For $v=dZf$, take the principal arguments $X_1,X_2$ of
\[
  v(m+1,n)/v(m,n),\qquad \e{-\omega m}v(m,n+1)/v(m,n)
\]
on the positive horizontal and vertical edges. At ties take either
sign of $\pi$ and enforce antisymmetry. Then
\begin{gather}
 A_d(f)=\sum_e F(X_e),\quad CX=2\pi k-\omega\mathbf1,\quad
 k\text{ integral},\quad\sum k=1,\label{curl}\\
 H_n:=\sum_m X_1(m,n)\equiv 2\pi n/d,\quad
 V_m:=\sum_n X_2(m,n)\equiv-2\pi m/d.\label{periods}
\end{gather}
Here congruences are modulo $2\pi$. The product around any square is $\e{-\omega}$, including
across the seams, and the real circulations sum to zero. The periods
follow by telescoping. Conversely these conditions suffice. Undo the
vertical factor and the horizontal seam multiplier, then multiply along
paths from a fixed vertex. The face and two fundamental loop products
are one, giving path independence and uniqueness up to a constant.

Call a field in $[-\pi,\pi]$ satisfying the charge condition in
\eqref{curl} without \eqref{periods} free, and denote its minimum
cost by $m_d$. The minimum exists by compactness since there are
finitely many possible charges $k$. Identify an oriented edge with
the dual edge going from the face on its left to the face on its
right. Then $C$ is divergence on the dual graph.

\begin{lemma}\label{cut}
For each free field $X$ there is a free field $Y$ with a single
unit charge and $|Y_e|\le |X_e|$ for every edge.
\end{lemma}
\begin{proof}
This is a case of the graph reduction in
\cite[preprint, Theorem~4.2]{GPS}. Scale the dual flow by
$1/(2\pi)$ and add a boundary sink receiving $1/d^2$ from each face.
My preliminary manuscript \cite{N} already used this sink but
omitted the citation to Garroni, Petrache and Spadaro's Theorem~4.2.
Here is
a direct cut proof. Use capacities $|X_e|/(2\pi)$, let $c(S)$ be
the capacity of the cut around a set of faces and put
$\mu(S)=|S|/d^2$. Then $c(S)\ge|k(S)-\mu(S)|$. Call a set bad
if $c(S)+\mu(S)<1$. Its charge is zero.

The intersection of any nonempty family of bad sets has charge zero. Otherwise take
a smallest violating family of $r$ sets. For $r=2$ the intersection
and union have opposite nonzero charges. Submodularity gives
$c(S)+c(T)\ge c(S\cap T)+c(S\cup T)\ge2-\mu(S)-\mu(T)$,
a contradiction. For $r\ge3$, partition the union $U$ into classes
of exact membership in nonempty subfamilies $J$. Inclusion--exclusion
gives charge $(-1)^{r-|J|}$ times the intersection charge for each
class. Adding the class cut bounds therefore gives
\[
 2\sum_i c(S_i)\ge2^r-1-\mu(U)\ge2r-2\sum_i\mu(S_i).
\]
An edge separating classes crosses at least one original cut and is
counted in at most two class boundaries. This contradicts badness.

The union of all bad sets has charge zero by inclusion--exclusion.
Choose a source outside it and attach a terminal with incoming
capacities $1/d^2$ from the faces. Every cut separating the source
from the terminal has capacity at least one. Use max-flow min-cut
\cite{FF} with both directions allowed on the original edges, cancel
opposite flows and multiply by $2\pi$. Equivalently, maximize the
flow on the compact capacity box. If it falls short of one, the
vertices reachable from the source by edges of positive residual
capacity exclude the terminal and exhibit a cut of capacity below one.
\end{proof}

\subsection{The convex reference}
Translate the prescribed charge to any face, using that face as dual
origin. Problem \eqref{convex} is feasible by connectivity, coercive
and strictly convex. Its solution is invariant under the square group
on the dual graph. There is a potential $P$ with
$F_c'(z_{ij})/2=P_i-P_j$ on a dual edge from $i$ to $j$, by
orthogonality to divergence-free flows. Let $e_{ij}$ denote the
horizontal flow from $(i,j)$ to $(i+1,j)$, so upward flow is
$e_{ji}$. The four outward flows at the source equal
$a=\pi/2-\omega/4$. Call the corresponding primal edges central.

On $0\le i<h$ the drops $P_{ij}-P_{i+1,j}$ are nonnegative
and attain their maximum at $(0,0)$. In fact subtracting the two
divergence equations at adjacent vertices yields a weighted mean
value equation for these drops away from $(0,0)$ in this strip.
The weights are positive divided differences of the increasing inverse
of $F_c'/2$, with any positive weight for identical arguments.
Reflection makes the drop at $i=-1$ the negative of that at $i=0$
and the drop at $i=h$ zero. A negative minimum or a maximum larger
than the source value would propagate along positive weights to
a contradiction at the boundary or source. Applying this also with
the source removed bounds all ordinary magnitudes by
$\max(G,L)$, where $G=e_{01}$, $L=e_{10}$. Thus all flows lie on
the sine branch. In particular
\begin{equation}\label{orth}
 \sum_e y_e\sin z_e=0\quad\text{whenever } Cy=0 .
\end{equation}

Put $m=e_{11}$, $p'=e_{02}$ and $q=e_{20}$.
Balance at $(1,0),(1,1),(2,0)$ and the potential drops around
the square with lower left corner $(1,0)$ give
\begin{gather*}
 2G+L=a-\omega,\qquad m=G-\omega/2,\qquad
 q=L-\omega-2p',\\*
 \sin p'=\sin G+\sin m-\sin L .
\end{gather*}
At $d=5$ the edge carrying $q$ crosses the reflection seam and $q=0$.
For every odd $d\ge5$, $q\ge0$. Consequently $G<.50$ and $L<.83$.
Indeed $L\ge.83$ forces $G<.371$ and $2\sin G<\sin L$.
If $G\ge.50$, then $m>.374$, $L<.571$ and $p'<.286$,
whereas $\sin(.50)+\sin(.374)-\sin(.571)>\sin(.286)$.

We will use one further consequence of monotonicity,
\begin{equation}\label{length}
 \sum_e |z_e|=O(d).
\end{equation}
Every nonzero flow points away from the source in graph distance,
as the flows across the equal-distance seams vanish. Multiply the
divergence equation by minus this distance and sum. The left side is
the displayed sum, and the right side is $2\pi$ times the average distance.

For the centered charge, the means in both directions vanish
by dual reflection. Row summation gives
$H_n-H_{n+1}=2\pi\mathbf1_{n=h}-2\pi/d$, hence $H_0=0$
by the zero mean. Similarly $V_0=0$ for the column periods.
This proves \eqref{periods}. Translating the charge by $(i,j)$
shifts the period residues by $-2\pi j/d,2\pi i/d$, respectively.
Of these translated convex minimizers, only the centered one is admissible.

\section{Uniform comparison near the minimum}\label{sec:comparison}

\begin{proposition}\label{pin}
Let $X$ be a free field of cost at most $m_d+10^{-5}$.
It has a single charge. If $z_r$ is the translate of $z$ with
that charge, at $b+r$, then
\[
 m_d=\sum_e F(z_e),\qquad \sum_e F(X_e)-m_d
 \ge .001\sum_e(X_e-(z_r)_e)^2 .
\]
\end{proposition}

\subsection{Excluding large angles}
Assume first that $X$ has a single charge and orient the central
square counterclockwise. We show that every magnitude is less
than $2.80$, and that central angles are less than $a+T$, where
$T=1.10$ for $d=5$ and $.96$ for $d\ge7$.

Select an edge with endpoints $(0,0),(1,0)$ in local coordinates
and vary the field by $\pm t$ times the gradient of a function $B$.
Rewrap to principal angles. This preserves the free condition,
though the charges can change. Start with $B=0$. For $0\le i,j\le2$ add the
$(i,j)$ entry (indices starting at zero) of
\[
 \frac1{36}\begin{pmatrix}18&6&2\\7&4&2\\3&2&1\end{pmatrix}
\]
at $(-i,\pm j)$ and subtract it at $(1+i,\pm j)$, counting $j=0$
once. At five the last row cancels. The absolute gradient is one
on the target edge, $1/3$ on the six edges of the two three-edge
detours and at most $1/3$ elsewhere. Summing squares off the target
gives $H=181/162$ at five and $13/12$ thereafter (the support fits
between zero columns).

If the angle has magnitude $x$ and the sum of the six detour
magnitudes is $D_0$, then
\begin{equation}\label{hess}
 \sum_e\cos X_e\,|\nabla B_e|^2
 \le \cos x+H-(.7D_0-1.62)/9 .
\end{equation}
Indeed $1-\cos v\ge.7|v|-.27$ on $[-\pi,\pi]$, by checking
the endpoints and the smaller positive critical point.
For a central edge $D_0\ge2\pi-2\omega$ by summing the two
remaining circulations in absolute value. For any edge
$D_0\ge2(x-\omega)$ by distance modulo $2\pi$.
At $x\ge a+T$ centrally or $x\ge2.80$ anywhere the right side
of \eqref{hess} is below $-.005$. Substitute $\omega=2\pi/25$
at five and the worst value $2\pi/49$ otherwise.
The mean change of cost is
$2\sum_e\cos X_e(1-\cos(t\nabla B_e))$. Since
$\sum|\nabla B|^4\le1+H/9<1.125$, taking $t=.15$ bounds this
above by $-.005t^2+1.125t^4/12<-10^{-5}$, which contradicts
the free minimum.

\subsection{Comparison along four detours}
Translate $z$ to the same charge as $X$ and put $y=X-z$.
By \eqref{orth} the excess over the convex solution is
$\sum_e \mathcal R(z_e,y_e)$, where
\begin{equation}\label{rem}
 \mathcal R(z,y)=2(\cos z-\cos(z+y)-y\sin z)=y^2 r(z,y),
\end{equation}
and $r(z,y)=2\int_0^1(1-s)\cos(z+sy)\,\dd s$.
On ordinary edges $r>.08$.
Indeed $|z+sy|\le(1-s).83+s(2.80)$, so use $r(.83,1.97)$.

The central deviations sum to zero. Each equals the sum of the
deviations along the outside three-edge detour around the adjacent
face, since $Cy=0$. These four paths are edge-disjoint.
In path order the base angles are $G,L,G$, by dual symmetry
and the orientation from one endpoint of the central edge to the other.
Figure~\ref{paths} shows the four paths. We claim that the three path remainders total at least $.232x^2$
for a central increase $x>0$. For a decrease $v>0$ the path and
central remainders together total at least $.26v^2$.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(268,108)
\thinlines
\put(12,37){\line(1,0){90}}
\put(12,67){\line(1,0){90}}
\put(42,7){\line(0,1){90}}
\put(72,7){\line(0,1){90}}
\put(12,37){\line(0,1){30}}
\put(102,37){\line(0,1){30}}
\put(42,7){\line(1,0){30}}
\put(42,97){\line(1,0){30}}
\thicklines
\put(42,37){\line(1,0){30}}
\put(72,37){\line(0,1){30}}
\put(72,67){\line(-1,0){30}}
\put(42,67){\line(0,-1){30}}
\put(57,52){\makebox(0,0){$+1$}}
\put(168,77){\line(1,0){68}}
\thinlines
\put(168,77){\line(0,-1){51}}
\put(168,26){\line(1,0){68}}
\put(236,26){\line(0,1){51}}
\put(202,88){\makebox(0,0){$a$}}
\put(156,51){\makebox(0,0){$G$}}
\put(248,51){\makebox(0,0){$G$}}
\put(202,14){\makebox(0,0){$L$}}
\end{picture}
\caption{The four central edges and their disjoint detours.
At right both routes run from the upper left to the upper right.
Their base sums differ by $\omega$ and their deviations agree.}
\label{paths}
\end{figure}

For an increase set $T_0=1.10$.
If any positive path deviation exceeds $T_0$, that edge suffices.
Indeed $\mathcal R(z,u)$ on $[T_0,2.80-z]$ has its minimum at an
endpoint, and both endpoints exceed $.27T_0^2$. For these tests
take $z=.83$, since $\mathcal R(z,2.80-z)$ decreases in $z$ and
the integral ratio decreases for positive increments here.
Otherwise discard negative increments and shorten positive ones
to total $x$. This is legitimate since $\mathcal R(z,u)$ increases
for $0\le u\le T_0$. For the resulting $u_i$ put $v_i=T_0u_i/x$.
Then $\mathcal R(z_i,u_i)/x^2\ge\mathcal R(Z_i,v_i)/T_0^2$
for upper bounds $Z_i$ on the bases. On $[0,T_0]$ we have
\[
 \mathcal R(.50,v)\ge .462v-.054T_0^2,\qquad
 \mathcal R(.83,v)\ge .462v-.080T_0^2 .
\]
After subtracting the line the difference is convex then concave,
with derivative $2(\sin(Z+v)-\sin Z)-.462$. Check the endpoints
and the tangent at the midpoint of the interval enclosing the first
critical point, on that interval. The intervals are $(.290,.291)$
and $(.490,.491)$ respectively. Summing gives the first claim.

For a decrease $v\le T_0$ retain only negative increments and
shorten their magnitudes to total $v$. This works since
$\mathcal R(z,-u)$ increases up to $u=\pi+z$ for $0\le z<\pi/2$.
For $0\le u\le T_0$,
\[
 r(z,-u)\ge 1-z^2/2+zu/3-u^2/12
\]
by the integral and $\cos t\ge1-t^2/2$. Checking corners gives
$.875,.655$ on $[0,.50]$, $[0,.83]$ respectively.
Cauchy--Schwarz gives $v^2/(2/.875+1/.655)>.26v^2$.
The center contributes nonnegatively. For $T_0\le v\le3T_0$, the
center alone suffices, since
\[
 r(a,-v)\ge2\sin a\,(v-\sin v)/v^2
 \ge \sin a\,(v/3-v^3/60)>.33 .
\]
These ranges cover all decreases by balance.

For positive central deviations $r(a,x)>-.306$, by using
$r(12\alpha,1.10)$ at five and $r(\pi/2,.96)$ otherwise.
Write $P_+,P_-$ for the sums of squares of positive and negative
central deviations. Then $P_+\le3P_-$ by balance. Reserve $.02$
of every ordinary remainder. The rest, with the central terms, is
at least
\[
 (.98\cdot.232-.306)P_+ + .98\cdot.26P_-
 \ge .0016(P_++P_-).
\]
This proves the claimed comparison with $\sum F(z_e)$ in the
single-charge case. All scalar tests here can for instance be made
using $3.1415926<\pi<3.1415927$ and Taylor expansion to degree
$28$ with error $|x|^{29}/29!$.

\subsection{Recovering the charge and imposing the periods}\label{sec:restore}
Take a minimizer of the free problem and apply Lemma~\ref{cut}.
The reduced field still has cost $m_d$. It has one charge, so
the comparison just proved bounds its cost below by
$\sum_e F(z_e)$. The reverse inequality follows because $z$ is free.
Thus $m_d=\sum_e F(z_e)$.

Now take any free field $X$ of cost at most $m_d+10^{-5}$ and let $Y$
be its reduction. The total cost removed is at most $10^{-5}$, and
every edge contributes a nonnegative amount to this removal.
For $0\le x\le x+r\le\pi$ we have $F(x+r)-F(x)\ge F(r)$.
Hence $|X_e|-|Y_e|<.005$, while $Y$ differs from the translated
reference by at most $.1$ on each edge. Off its charged face
there is at most one central edge per face. The original sum of
absolute angles there is at most
$\pi/2+3(.83)+4(.105)<2\pi-\omega$. Thus all those charges
vanish also for $X$. The single-charge comparison applies directly
to $X$, proving Proposition~\ref{pin} without assuming that reduction
preserves signs.

\begin{proof}[Proof of Theorem~\ref{minimum}]
The centered solution satisfies the periods and hence reconstructs
an admissible $w$. Explicitly, start at $v(0,0)=1$, multiply by
$\e{z_1(m,n)}$ to step right and by $\e{z_2(m,n)+\omega m}$ to
step up within the square. Take $w=Z^{-1}(v/d)$.
By Proposition~\ref{pin} any other minimizing
field is a translate. Only the centered one has the required
periods. Normalize $dZw(0,0)=1$. Conjugation and $F_+$ preserve
admissibility, energy and this normalization by \eqref{transport}.
Uniqueness therefore gives the asserted symmetries.

At five we can find the reference without solving
\eqref{convex}. Substitute the four phases of $p(u_*)$ from
Section~\ref{sec:core} into \eqref{edges}. The absolute edge angles
and counts are
\[
\begin{array}{c|rrrrrrr}
 |z_e|&0&\alpha&u_*&3\alpha-u_*&4\alpha-u_*&2u_*+2\alpha&12\alpha\\\hline
 \#&10&8&8&8&8&4&4 .
\end{array}
\]
The central edges have angle $12\alpha$ counterclockwise.
No other face can carry charge since it has at most one central
edge. Stationarity on the circle implies full phase stationarity.
Indeed the derivative is an invariant linear functional under rotation
and signed reflection in \eqref{ratios}. Averaging any tangent vector
gives a multiple of the circle tangent. Thus $\sin z$ is orthogonal
to gradients. It also has zero mean by quarter-turn symmetry
(the horizontal angle at $(m,n)$ is minus the vertical one at
$(n,-m-1)$, and the vertical one equals the horizontal one at
$(n,-m)$). A curl-free field is a gradient plus its means, by
subtracting the periods and integrating. This proves \eqref{orth} for this field,
hence convex optimality since all angles are strictly within
$(-\pi/2,\pi/2)$.
\end{proof}

\section{Sharp savings at every radius}\label{sec:profile}

We prove Theorem~\ref{profile}. This section alone uses Kim's
quantitative estimates. Put $\beta_*=u_*-\varphi$ and
\[
 L(u)=\cos u+\cos(4\alpha-u)+\cos(3\alpha-u)
                         +\tfrac12\cos(2u+2\alpha).
\]
Thus $L'=J$ and the saving on the circle is
$16[L(\varphi+\beta)-L(\varphi)]$.

\subsection{Bounds at five}
We record enough precision to separate the sides:
\begin{equation}\label{numbers}
 .094955867<\varphi<.094955869,\qquad
 .12775944<u_*<.12775945 .
\end{equation}
Here are details for reproducing these short scalar calculations.
In the backwards recurrence of Section~\ref{sec:core} put
$\lambda=.24350891213$ and $.24350891216$ in turn.
All denominators exceed $1$, and $10^{11}(r_1+\lambda/2-1)$
lies respectively in $(-3,-1)$ and $(2,4)$. The intervening root
gives the ground state by positivity. Normalize $g_0=1$ for this
calculation and multiply the ratios, which increase with $\lambda$.
Substituting into the five terms of $z_{12}$ gives
\[
 .7558787887<\Re z_{12}<.7558787890,\qquad
 .0719916301<\Im z_{12}<.0719916304 .
\]
Compare with the two tangents in \eqref{numbers}. For $u_*$,
$10^8 J$ lies in $(2,3)$ and $(-3,-2)$ at the stated endpoints.
All these tests can use $3.141592653589793<\pi<3.141592653589794$,
Taylor polynomials through degree $30$ for arguments reduced to
$[-\pi,\pi]$, error at most $|x|^{31}/31!$, and rounding outwards
to multiples of $10^{-14}$ after elementary operations.
In particular $J(.094955867)<.153$, $.0327<\beta_*<.033$ and
$16[L(u_*)-L(\varphi)]\in(.0400737,.040074)$.
For the last bound evaluate $L$ at the left endpoints in
\eqref{numbers} and allow errors $2\cdot10^{-9}(.153)$ and
$5\cdot10^{-16}$ respectively, using $L'=J$, $J(u_*)=0$ and
$|J'|\le5$.

\subsubsection*{Kim's array at side five}
For the proximity question in \cite[v1.0.1, \S9, item 3]{K},
we can quantify the scaled energy excess at five. In
\href{https://github.com/karma012382/finite-hermite-gabor-noncritical-lean4/blob/v1.0.1/data/windows_d5_19.json}{\texttt{data/windows\_d5\_19.json}}
of that version take key $5$. For the pair $(a,b)$ at zero-based
index $5q+r$ set $X(q,r)=(a+\ii b)^2/(a^2+b^2)$ as in
\texttt{verify.py}. The window $f_K$ with $5Zf_K(m,n)=X(-n\bmod 5,m)$
satisfies
\[
 3.84\cdot10^{-8}< A_5(f_K)-a_5 <3.85\cdot10^{-8}.
\]
This measures energy only. Sum $2-2\Re z$ over the $50$
transported edge ratios $z$ in \eqref{edges},
including the multiplier $\e{2\pi n/5}$ on the horizontal seam.
For $a_5$ use the angle counts in the proof
of Theorem~\ref{minimum}, inserting $.12775944$ for $u_*$.
By \eqref{derivative} and \eqref{numbers} this costs at most
$40(10^{-8})^2$ by stationarity. With $\pi$ replaced by
$3.141592653589793$, reduce transport angles to $[-\pi,\pi]$
and use the degree-$30$ Taylor polynomials in rational arithmetic.
The error per sine or cosine is below $2\cdot10^{-15}$ including
the change in $\pi$. Thus
\[
 \begin{aligned}
 10.36563457429&<A_5(f_K)<10.36563457430,\\
 10.36563453587&<a_5<10.36563453589 .
 \end{aligned}
\]

\subsection{Why breaking symmetry cannot help}
For $0<r\le r_*:=2\sqrt8\sin(\beta_*/2)<.094$, write the phase
ratio to $p$ as $\e{x}$ with principal real increments $x$.
The ball is given by
$\sum 2(1-\cos x)\le r^2$ and every $|x|<.095$.
It is convex in this box. The energy is convex there too.
At $p$ the central angles have magnitude $12\alpha$ and all
others are below $.51$ by the edge list at the end of
Section~\ref{sec:comparison}, with $u_*$ replaced by $\varphi$.
In the box these magnitudes change by at most $.19$.
Thus the cosine weights in the Hessian are above $-.13$ centrally
and $.76$ elsewhere. For every variation, the sum of squared
central differences is at most three times the ordinary sum by
the four disjoint detours. Hence the Hessian is positive except
on constants.

Average $x$ over rotation and signed reflection. This preserves the
ball and cannot increase energy. By \eqref{ratios} the average is
$\beta s$. Its distance constraint is $2\sqrt8|\sin(\beta/2)|\le r$.
Since $J$ is positive up to $u_*$ in this range, the best choice is
$\beta=2\arcsin(r/(2\sqrt8))$. For $r\ge r_*$ use
Theorem~\ref{minimum}. Consequently
\begin{equation}\label{value}
 B_5(r)=16[L(\varphi+\beta)-L(\varphi)],\qquad
 \beta=2\arcsin\frac{\min(r,r_*)}{2\sqrt8}.
\end{equation}

\subsection{A common edit on the larger grids}
Use doubled coordinates $(P,Q)=(2m-d,2n-d)$ modulo $2d$.
Add $\beta$ on the rotation orbit of $(3,1)$ and $-\beta$ on its
reflection, as in \cite[\S7]{N} and \cite[proof of Theorem C]{K},
but with the angle in \eqref{value}. At five this is exactly
$\beta s$. At every side it preserves reality, both Fourier
symmetries and the initial sample by \eqref{ratios}, with scaled
distance $2\sqrt8\sin(\beta/2)$. Nonvanishing follows from
\cite[Theorem B]{K}. Let $\tau_d$ denote the sum of the four
transported sines at $(3,1)$ as in \eqref{torque}. We claim
$\tau_d>.162$ for odd $d\ge7$.

For $7\le d\le19$ take the column $\tau_W(3,1)$ in
\cite[\S6, table of small dimensions]{K}, whose smallest lower
bound in this range is $.162961$. For $d\ge21$ use the local
phase estimate of \cite[\S4, local estimate in the proof of Theorem B]{K}.
In the gauge of that paper the ideal phase is
$(P+\ii Q)/|P+\ii Q|$, with added angle $\eta(P,Q)/d^2$ where
$|\eta|\le1/2$ for $P^2+Q^2\le26$ and $\eta=0$ on the diagonals.
In the order $(5,1),(1,1),(3,3),(3,-1)$ the transported angles
differ from the ideal relative angles by
\[
 \delta_j=(\pi c_j+\eta_j-\eta_0)/d^2,\qquad
 c=(1/2,-1/2,-3/2,3/2).
\]
Indeed the forward horizontal and vertical transports add
$\pi Q/(2d^2)$ and $-\pi P/(2d^2)$ respectively in this gauge
\cite[\S2]{K}. The ideal cosines are
$(8/\sqrt{65},2/\sqrt5,2/\sqrt5,4/5)$.
Their dot product with $c$ has magnitude below $.1$.
Keeping this cancellation in the first-order terms gives
\[
 \tau_d\ge\frac2{\sqrt5}-\frac1{\sqrt{65}}-\frac35
   -\frac{3+\pi/10}{441}-2(5.72/441)^2>.162 .
\]
Here the two diagonal errors vanish and $|\delta_j|\le5.72/441$.

The initial derivative of the saving is $16\tau_d$ by symmetry.
In particular every sufficiently small positive angle gives descent.
Of the affected edges, 24 have increment of magnitude $\beta$ and
four join the orbits with increment $2\beta$, as seen from the
neighbor list. Thus the saving is at least $16\tau_d\beta-40\beta^2$.
At five, $-J'>4.5$ from $\varphi$ to $u_*$ by \eqref{numbers}
and the cosine bound. Hence
\[
 B_5(r)\le16(.153\beta-2.25\beta^2)
       <16(.162\beta-2.5\beta^2)\le B_d(r),
\]
since $0<\beta<.033$. Both extremal comparisons use real
Fourier-fixed windows with their first sample prescribed, so the
same conclusion holds with those restrictions. This proves
Theorem~\ref{profile}.\hfill$\square$

\section{Moving the charged face}\label{sec:shifts}

Write $A=a_d$, $\delta=A_d(f)-A$ and use $\langle\,\cdot\,\rangle$
for the average over grid vertices. All edge norms use sums.
Constants in $O(\cdot)$ and $\lesssim$ are uniform in $d$.
We have $A\sim 2\pi\log d$ by \cite{P}.

\subsection{A test and a decomposition}
For $g=T^{-1}w$ we have, for large $d$,
\begin{equation}\label{test}
 \rho(g,w)^2=\frac{A}{2d^2},\qquad
 A_d(g)-A=2(1-\cos\omega)(d^2-A/4).
\end{equation}
Indeed the two terms in \eqref{cost} agree at $w$, and the correlation
with its shift is real and tends to one. In \eqref{osc} only the
potential energy changes. Use evenness and
$\sum_l \cos(\omega l)w_l^2=1-A/(4d^2)$. The quotient is therefore
$A/(8\pi^2)+O(A^2/d^2)$.

Call a competitor competitive if its quotient is at least this test
value. Since $\rho^2\le2$, it has $\delta=O(1/A)$ and thus a single
charge for large $d$. More generally take any $\delta\le10^{-5}$
and write $r=(i,j)$ for the displacement of the charge, with centered
representatives, $R=|r|$. Proposition~\ref{pin} and $C(X-z_r)=0$ give
\[
 y=X-z_r=\mu+\nabla q,\qquad \langle q\rangle=0,\qquad
 d^2|\mu|^2+\|\nabla q\|_2^2\le1000\delta ,
\]
with a constant field $\mu$ and periodic real $q$.
The periods give $d\mu\equiv(2\pi/d)(j,-i)$ modulo $2\pi$.
Since $d|\mu|\le.1$, we have $\mu=\omega(j,-i)$ and
$s:=d|\mu|=2\pi R/d$. Set
\[
 g_r=M^jT^{-i}w,\qquad U=\frac{Zg_r}{Zw}.
\]
In fact $Zg_r(m,n)=\e{\omega jm}Zw(m-i,n-j)$.
Its edge phases are $z_r+\mu$, so $Zf=Zg_r\,\e{q}$ up to
a constant phase. In particular
\begin{equation}\label{rho}
 \rho(f,w)^2=2-2|\langle U\e{q}\rangle|.
\end{equation}

Define $Q(q)=\sum_e\cos((z_r)_e)|\nabla q_e|^2$. We have
\begin{equation}\label{poin}
 \langle q^2\rangle\lesssim\|\nabla q\|_2^2\lesssim Q(q).
\end{equation}
The first inequality follows from the spectral gap $4\sin^2(\pi/d)$
for differences on the torus. For the second, each central difference
is the sum along its ordinary detour, where the weights exceed $.67$.
When $R=0$ this proves $\rho(f,w)^2\le\langle q^2\rangle=O(\delta)$.
When $R>0$ the excess is at least $.001(2\pi/d)^2$.
This proves finiteness of $K_d$ for each $d$ and excludes centered
competitors for large $d$.

For later use Taylor expansion and \eqref{orth} give
\begin{equation}\label{energy}
 \delta=s^2+Q(q)+O\bigl((\sqrt A/d)(s^2+Q(q))+s^3/d+Q(q)^{3/2}\bigr).
\end{equation}
Indeed $\sum(1-\cos z_e)=A/2$, so the constant-field error is
$O(As^2/d^2)$. In the cross term subtract one from the cosine
and use $\|1-\cos z\|_2\le\sqrt A$. The cubic remainder is
bounded by a constant times $\sum(|\mu|^3+|\nabla q_e|^3)$.

\subsection{Excluding longer moves}
For $R>1$ we claim that for an absolute $c>0$,
\begin{equation}\label{loss}
 \|g_r-w\|^2\le (A/(8\pi^2)-c)s^2+O(s^4).
\end{equation}
Writing $V=M^j$, $W=T^{-i}$, reality and evenness of $w$ give
\begin{align*}
 \|VWw-w\|^2
 &=\|(W-I)w\|^2+\|(V-I)w\|^2\\
 &\quad-\tfrac12\|(V-I)(W-I)w\|^2
 +(1-\cos(\omega ij))\sum_l\cos(\omega jl)w_l^2 .
\end{align*}
To see this expand the mixed square and shift indices in the
term with $w_{l-i}^2$. The last term is $O(s^4)$.
Telescoping bounds the first two by $R^2 A/(2d^2)$ in total.

There is a strict loss in telescoping for any component of length
$k\ge2$. For $S=T,M$ or their inverses, group $\lfloor k/2\rfloor$
pairs of consecutive increments. Each pair has squared norm
$4\|(S-I)w\|^2-\|(S-I)^2w\|^2$ by the parallelogram law.
Cauchy--Schwarz with weights equal to the group lengths gives
\[
 \|(S^k-I)w\|^2\le k^2\|(S-I)w\|^2
 -\tfrac k2\lfloor k/2\rfloor\|(S-I)^2w\|^2 .
\]
The last norm is at least $c_0/d$, where
$c_0=2\sin(6\pi/25)-.83>0$. Indeed for $T$ compare successive
horizontal chords in $dZw$, one central and one ordinary. The
reverse triangle inequality gives this bound, and Fourier invariance
gives it for $M$. Taking the longer component proves \eqref{loss}
except when $|i|=|j|=1$. In that case the mixed norm is itself
at least $c_0/d$. Apply $V-I$ to the horizontal differences:
it compares parallel chords in adjacent rows after unimodular
transport. Use a central edge and the opposite ordinary edge of
the neighboring \emph{exterior} square.

Phase adjustment cannot recover this loss. First,
\[
 \langle|U-1|\rangle\lesssim s,\qquad
 \langle|U-1|^2\rangle^{1/2}\lesssim\sqrt A\,s .
\]
For the first estimate follow $-j$ vertical steps then $-i$ horizontal
steps. Their transported product is $U$, and each step costs at most
$d^{-2}\sum|z_e|$ on average by \eqref{length}. The second follows
from telescoping in signal norm. With $L=A^{1/4}$ split $q$ into
Fourier modes of length at most $L$ and the rest. The first part has
supremum at most $O(L\sqrt{Q(q)})$ by counting modes and \eqref{poin}.
The rest has root mean square $O(\sqrt{Q(q)}/L)$ by the difference
multipliers. Thus
\[
 \langle |U-1||q|\rangle=O(A^{1/4})s\sqrt{Q(q)} .
\]
By expanding $\langle |U\e{q}-1|^2\rangle$, the squared distance
is at most the right side of \eqref{loss} plus
$O(A^{1/4}s\sqrt{Q(q)}+Q(q))$. For competitive windows
\eqref{energy} gives $\delta\ge(1-O(\sqrt A/d))s^2+Q(q)/2$.
Subtract the test quotient times this lower bound. Maximizing the
resulting quadratic in $\sqrt{Q(q)}$ contributes $O(A^{-1/2}s^2)$
against the loss $cs^2$, and $s=o(1)$. This is impossible.

\subsection{The four extremizers}
Now $R=1$ and $s=2\pi/d$. For competitive windows
$\sqrt{Q(q)}=O(s)$ by the same lower bound on $\delta$ and
$\rho(f,w)\le\|g_r-w\|+\langle q^2\rangle^{1/2}$.
A maximum exists for large $d$, since near the minimizing ray the
charge stays centered by continuity and the quotient is uniformly
bounded there.

For fixed $r$, all maximizers thus lift to a convex ball
$\|\nabla q\|_2\le C/d$ of mean-zero phases. On this ball the
second derivative of the excess in any direction $h$ is at least
$c_1\|\nabla h\|_2^2$, by \eqref{poin} and the uniform $O(1/d)$
change in angles. The nonnegative function $K_d\delta-\rho^2$
is the maximum over $\theta$ of
\[
 K_d\delta-2+2\Re\langle U\e{q-\theta}\rangle .
\]
Uniformly in $\theta$, the second derivative is at least
$c_1 K_d\|\nabla h\|_2^2-2\langle h^2\rangle$.
Thus the maximum retains a positive strong convexity bound and
has at most one zero.
By \eqref{transport} the Fourier transform rotates faces about
$b$. The output face $(m,n)$ takes its values from the input
face $(n,-m-1)$, so $F_+$ sends $(i,j)$ to $(-j,i)$.
It preserves the quotient, giving exactly four extremizers up to phase.

\subsubsection*{Near equality}
In fact, if the deficit $\mathcal D=K_d-\rho^2/\delta$ is $o(1)$,
then $R=1$ eventually. In the lift for that face, let $q_*$ be the
maximizer. Then
\[
 \mathcal D\asymp A d^2\|\nabla(q-q_*)\|_2^2.
\]
Indeed $R=0$ still gives a bounded quotient. For $R>1$, lowering
the test threshold by $o(1)$ only adds $o(s^2+Q)$ to the
comparison against the strict loss, absorbed by the negative
terms in $s^2$ and $A Q$. At $R=1$ we again get $Q=O(s^2)$,
so $\delta\asymp d^{-2}$. Throughout the lift ball,
$|\langle U\e{q}\rangle|\ge1/2$ by \eqref{test} and \eqref{poin}.
Differentiating the modulus twice thus costs $O(\langle h^2\rangle)$
in direction $h$. The Hessian of $K_d\delta-\rho^2$ is bounded
above and below by positive multiples of $A\|\nabla h\|_2^2$.
Integrate from its zero and stationary point $q_*$ and divide by
$\delta$.

\section{The sharp constant}\label{sec:res}

We finish the proof of Theorem~\ref{sharp} by deriving a scalar
equation. With $a_0=A/(8\pi^2)$, let $\Lambda>a_0$ solve
\begin{equation}\label{res}
 \Lambda=a_0+\frac{1}{8\pi^2}
 \sum_{k\in\Z^2\setminus\{0\}}
 \frac{1}{|k|^2(4\pi^2\Lambda |k|^2-1)} .
\end{equation}
For large $d$ the right side is decreasing and bounded on
$[a_0,\infty)$, giving a unique solution there. We show that
\[
 K_d=\Lambda+O((\log d)^2/d).
\]
Expanding the absolutely convergent sum gives \eqref{asym}.
In particular the bare shift \eqref{test} misses the positive
second term.

\subsection{The quadratic problem}
Take $r=(1,0)$ by symmetry, write $q=s u$, $\langle u\rangle=0$,
and assume $\|\nabla u\|_2$ bounded. Write $h=\Im U$,
$\ell(u)=d\langle hu\rangle$ and $\epsilon_d=(\log d)^2/d$.
Then
\begin{align}
 \rho(f,w)^2/s^2&=a_0+\ell(u)/\pi+\langle u^2\rangle
                   +O(\epsilon_d),\label{quad}\\
 \delta/s^2&=1+Q(u)+O(\sqrt A/d).\notag
\end{align}
Indeed $\langle U\rangle$ is real and tends to one. In the real part
of \eqref{rho} the quadratic term can use $1$ in place of $\Re U$,
since $\langle 1-\Re U\rangle=A/(4d^2)$ and
$\|u\|_\infty=O(\sqrt{\log d})$ as seen below. The imaginary part
of $\langle U\e{su}\rangle$ is $O(s\sqrt A/d+s^2)$ by
$\langle u\rangle=0$ and Cauchy--Schwarz, and enters the modulus
only quadratically. The energy estimate follows from \eqref{energy}.

Put $\lambda=\Lambda$ and let $b$ represent $\ell$ for the positive
form $B(u)=\lambda Q(u)-\langle u^2\rangle$ on mean-zero functions,
so $B(b,u)=\ell(u)$ by polarization. The maximum of
$\ell(u)/\pi-B(u)$ is $\ell(b)/(4\pi^2)$ at $u=b/(2\pi)$.
We claim that
\begin{equation}\label{res2}
 \ell(b)=\frac12\sum_{k\in\Z^2\setminus\{0\}}
 \frac{1}{|k|^2(4\pi^2\lambda |k|^2-1)}+O(\epsilon_d),
 \qquad \|\nabla b\|_2=O(1/\lambda).
\end{equation}
This suffices. Subtract $\lambda\delta/s^2$ from the first line
of \eqref{quad}. By \eqref{res} the maximum of the resulting
quadratic expression is $O(\epsilon_d)$, with error of the same
order since $\lambda=O(A)$. This applies to the extremizers already
located, and the maximizing quadratic test itself is realized by
multiplying $Zg_r$ by $\e{s b/(2\pi)}$. Its lift is small enough
to avoid any wrapping. Dividing by $\delta/s^2\gtrsim1$ gives
both bounds.

\subsection{Computing the dual norm}
Use centered frequencies and Fourier coefficients normalized by
$d^{-2}$. The forward difference symbols are
$D_j(k)=\e{2\pi k_j/d}-1$, with
$\sigma_k=|D_1|^2+|D_2|^2\asymp |k|^2/d^2$. Thus
$\sum_{k\ne0}\sigma_k^{-1}=O(d^2\log d)$ on the grid. By Parseval
and Cauchy--Schwarz,
$\|u\|_\infty\le\sum_{k\ne0}|\widehat u(k)|
\lesssim\sqrt{\log d}\|\nabla u\|_2$.

The function $h$ is a signed translate of $\sin z_1$.
By \eqref{orth}, the field $\sin z$ has zero mean and is orthogonal
to gradients. Project $z$ onto this same space. In each nonzero
mode this preserves its curl, whose modulus is $2\pi/d^2$ by
\eqref{convex}. The curl row is $(-D_2,D_1)$, so the first component
of the projection has modulus $2\pi|D_2|/(d^2\sigma_k)$.
Since $\sum |z_e-\sin z_e|=O(A)$ and projection in each mode
has norm one,
\begin{equation}\label{symbol}
 |\widehat h(k)|=\frac{2\pi|D_2|}{d^2\sigma_k}+O(A/d^2).
\end{equation}

First replace $Q$ by $\|\nabla u\|_2^2$ and denote the corresponding
representative by $b_0$. For $k\ne0$,
\[
 \widehat b_0(k)=\frac{\widehat h(k)}{d(\lambda\sigma_k-d^{-2})},
 \qquad
 \ell(b_0)=\sum_{k\ne0}\frac{|\widehat h(k)|^2}{\lambda\sigma_k-d^{-2}} .
\]
In the square root of this sum the error in \eqref{symbol} costs
$O(A\sqrt{\log d}/(d\sqrt\lambda))$ by the triangle inequality.
The main term squared and divided by the denominator is
\[
 \frac{k_2^2}{|k|^4(4\pi^2\lambda|k|^2-1)}
 \bigl(1+O(|k|^2/d^2)\bigr)
\]
by the sine formula for $|D_j|$. The error sums to
$O(\log d/(\lambda d^2))$ and the omitted tail to $O(1/(\lambda d^2))$.
Interchanging coordinates gives the sum in \eqref{res2}. Its square
root is $O(\lambda^{-1/2})$, so squaring back adds an error
$O(A\sqrt{\log d}/(d\lambda)+A^2\log d/(d^2\lambda))$.
This proves the asserted expansion for $\ell(b_0)$.

Finally \eqref{symbol} gives
\[
 \|\nabla b_0\|_\infty
 \lesssim\frac1{d\lambda}\sum_{k\ne0}
 \frac{|\widehat h(k)|}{\sqrt{\sigma_k}}
 \lesssim\frac{\log d+A}{d\lambda}.
\]
The unweighted computation bounds $|\ell(u)|\lesssim\|\nabla u\|_2$
by Cauchy--Schwarz. Since $B(u)\gtrsim\lambda\|\nabla u\|_2^2$
by \eqref{poin}, this proves the claimed bound on $\nabla b$.
Subtracting the two equations for the representatives gives
\[
 |B(b-b_0,u)|\le
 \lambda\sqrt A\,\|\nabla b_0\|_\infty\|\nabla u\|_2 ,
\]
using $\|1-\cos z\|_2\le\sqrt A$.
Thus $\|\nabla(b-b_0)\|_2=O(\epsilon_d)$, proving
\eqref{res2} and completing the proof.\hfill$\square$

\section{The additive limit}\label{sec:limit}

We prove Theorem~\ref{gap}. Use the half-integer lattice
$\mathcal V=(\Z+\tfrac12)^2$, with faces indexed by their centers
in $\Z^2$. Let $\beta$ be the principal phase differences of
$V(x)=(x_1+\ii x_2)/|x|$ on nearest-neighbor edges. The four
edges around zero have angle $\pi/2$ counterclockwise. With
$\nabla\xi(x,x')=\xi(x')-\xi(x)$ put
\begin{equation}\label{infgain}
 \Gamma=\sup_{\xi:\mathcal V\to\R\ \mathrm{finitely\ supported}}
 2\sum_e\big[\cos(\beta_e+\nabla\xi_e)-\cos\beta_e\big].
\end{equation}
As before, sum once per edge. Kim's patch argument
\cite[\S7]{K} gives the lower bound on the lower limit by any
one such gain, using doubled coordinates. The issue for the reverse
bound is that minimizing changes need not stay in any fixed box.

\subsection{Subtracting a divergence-free field}
Write $h=1/d$ in this section. By Park \cite[(U3), (U13)--(U14)]{P}
the energy of the normalized samples of
\[
 H(x,y)=e^{-\pi x^2}\sum_{n\in\Z}e^{-\pi n^2-2\pi n(x+\ii y)}
\]
differs from $A_d(p)$ by $O(h\log(1/h))$. Indeed, apart from a
positive constant this is his Gaussian transform. The two phase
arrays differ in counting norm by $O(h\sqrt{\log(1/h)})$, the
pair of differences in \eqref{edges} has norm at most $2\sqrt2$
as an operator and the Gaussian energy is $O(\log(1/h))$.
Write $A^h$ for that energy. Multiplying the samples by
$\e{\xi}$ at the corresponding offsets from $b_0=(1/2,1/2)$
gives admissible phases. The simple conformal zero at $b_0$
\cite[Appendix A.3]{P} gives the model $V$ up to constant phase
at fixed offsets in mesh units. The transport factors there tend
to one. For any fixed edit only finitely many edges, including
those crossing its boundary, enter the gain. Thus
$\liminf(A^h-a_d)\ge\Gamma$.

The function $G=-\log|H|$ is periodic, smooth away from this
single zero modulo periods, and equals $-\log|\,\cdot-b_0|$ plus
a smooth term of value $c_0$ at $b_0$. The sum in $H$ is
holomorphic in $x+\ii y$, so
\[
 \dd\arg H-2\pi x\,\dd y=G_y\,\dd x-G_x\,\dd y.
\]
Let $\beta^h$ be the integrals of this periodic form on mesh edges.
These are lifts of the transported angles, including the seams
since $H(x+1,y)=\e{2\pi y}H(x,y)$ and $H(x,y+1)=H(x,y)$.
Their circulation is exactly $2\pi\mathbf1_b-2\pi h^2\mathbf1$
with $b$ the face centered at $b_0$. Set $s^h=C^\top U^h$,
where $U^h$ samples $G$ at face centers with central value
$\log d+c_0$. For example, a rightward edge uses the value above
minus the one below.

For periodic distance $r$ from $b_0$ to the edge midpoint in mesh
units, uniformly when $r\ge3$,
\[
 |\beta^h|+|s^h|\lesssim r^{-1},\qquad
 |\beta^h-s^h|\lesssim r^{-2}.
\]
Indeed the first and second derivatives of $G$ are respectively
$O((hr)^{-1})$ and $O((hr)^{-2})$ on both crossing segments.
Both differences use the same midpoint derivative times $h$ up
to $O(r^{-2})$. At fixed offsets $\beta^h\to\beta$ by integrating
the angular form of the logarithmic singularity, and
$s^h\to s=C^\top U$ for $U(0)=0$, $U(j)=-\log|j|$ elsewhere.
In particular $\sin\beta-s\in\ell^2$.

\subsection{No gain is lost at infinity}
Let $z$ be the centered solution of \eqref{convex}. The field
$y^h=z-\beta^h$ has zero real curl, so
$\sum s^h_e y^h_e=0$. Hence
\[
 0\ge a_d-A^h=\sum_e L^h_e(y^h_e),\qquad
 L^h_e(t)=2[\cos\beta^h_e-\cos(\beta^h_e+t)-s^h_e t].
\]
Outside a fixed box, $|\beta^h_e|,|z_e|\le .83$ by
Section~\ref{sec:flow} and the preceding estimates. There
$L^h_e(y^h_e)\ge .67|y^h_e|^2-O(r^{-2})|y^h_e|
\ge .3|y^h_e|^2-O(r^{-4})$ by Taylor's theorem. Inside the
box all entries and summands are bounded. The number of midpoints
per unit shell is $O(1+r)$, so $\|y^h\|_2$ and $A^h-a_d$ are
uniformly bounded.

Take a subsequence realizing the upper limit of $A^h-a_d$ and
then a pointwise convergent subsequence of $y^h$ in centered
coordinates. Its limit $y\in\ell^2$ is curl-free. It vanishes on
the four central edges since $a\to\pi/2$, and
$|\beta_e+y_e|\le .83$ elsewhere. Represent edge midpoints in
a centered half-open period square and extend summands by zero.
The preceding summable lower correction and Fatou's lemma give
\[
 -\limsup(A^h-a_d)\ge\mathcal L(y),\qquad
 \mathcal L(u)=2\sum_e[\cos\beta_e-\cos(\beta_e+u_e)-s_eu_e].
\]
The grouped sum is absolutely convergent and continuous in
$\ell^2$. Its linear coefficient is $2(\sin\beta-s)$ and the
remaining derivatives are bounded by $2|u_e|$.

Finite-support gradients are dense in the closed space of
curl-free $\ell^2$ fields. A field in that space orthogonal to
these gradients has zero divergence as well. Taking differences
of the two equations gives the scalar lattice Laplace equation
for each component. A nonzero square-summable component attains
its largest absolute value, contradicting the mean value property
and decay at infinity. For a finitely supported $\xi$,
$\sum_e s_e\nabla\xi_e=0$ by $C\nabla\xi=0$, with no boundary
term. Thus $\mathcal L(y)\ge-\Gamma$ by density.
Together the bounds give convergence and $\mathcal L(y)=-\Gamma$.

\subsection{A reproducible enclosure}
Here are details of the integer certificate from \cite[\S6]{N},
using only the weaker curvature bound $.67$ proved here.
For a compact trial let $z'=\beta+\nabla\xi$, with zero central
changes and $|z'_e|\le .83$ elsewhere. Let $W$ be any face array
equal to $U$ outside a finite box. With $G_0=-\mathcal L(\nabla\xi)$,
\begin{equation}\label{cert}
 G_0\le\Gamma\le G_0+\|\sin z'-C^\top W\|_2^2/.67 .
\end{equation}
Indeed interpolate from $\nabla\xi$ to $y$. Ordinary cosines
exceed $.67$ throughout and the central values are fixed.
The linear term pairs $2(\sin z'-C^\top W)$ with $y-\nabla\xi$,
since $W-U$ has finite support and the change is curl-free.
Complete the square.

In \texttt{math/gap.py} of \cite{N} take $R=512$, $P=2^{47}$,
$B=2^{88}$. The trial uses $\tan(\xi/2)=k/P$, $10|k|\le P$
for $|x|_\infty<R$ and zero outside, with odd reflection across
axes and diagonals. The symmetric $W$ uses multiples of $1/P$
on $|j|_\infty\le R$. To generate the integers start at zero
edit. Repeat 24 times, adding the inverse positive Dirichlet
Laplacian applied to the outgoing divergence of $\sin z'$ on
the edit box. Solve $CC^\top W=C\sin z'$ in the face box with
exterior values $U$. Round the two scaled arrays in one octant,
then impose the symmetries. Only the following checks matter.

Check horizontal midpoints $(i,j+1/2)$ with $|i|\le R$,
$|j+1/2|\le R+1/2$. For $0\le i,j\le R$ use multiplicity
four if $i>0$ and two otherwise, and double for vertical edges.
Compute relative phases from doubled endpoint vectors by the
rational rotations $(P+\ii k)/(P-\ii k)$. For the product
$\sqrt n$ of the doubled lengths use $\lfloor B\sqrt n\rfloor/B$
by integer square root and floor each component at scale $B$.
The error is below $3/B$ since the component has modulus at
most one and $n\ge1$. Ordinary cosines after this allowance
exceed $.72$, sufficient since $|\beta|\le\pi/2$, $|\xi|\le .2$.
For exterior faces of squared radius $n$ put $m=\lfloor\log_2 n\rfloor$
and use
\[
 -\tfrac12\log n=-m\operatorname{arctanh}(1/3)
 -\operatorname{arctanh}((n-2^m)/(n+2^m)).
\]
Floor the first 33 odd terms individually at scale $B$. Each
series tail is at most $3^{-67}/(67(1-1/9))$. Since $m\le20$,
$4096/B$ covers the residual error per edge.

Outside these rectangles there is no gain. At a horizontal
midpoint $w$ in complex notation set $r=|w|\ge R+1$ and
$t=1/(2w)$. The angle is the imaginary part of
$\log(1+t)-\log(1-t)$ and the transverse difference is minus
the real part with $\ii t$ replacing $t$. The linear terms agree.
Including the sine remainder gives
\[
 |\sin\beta_e-s_e|\le
 \frac{4|t|^3}{3(1-|t|^2)}
 +\frac16\left(\frac{2|t|}{1-|t|^2}\right)^3
 <.34/r^3 .
\]
In maximum norm the shell $[n,n+1)$ has $16n+4$ midpoints
of both orientations together. Thus the squared tail is below
$.34^2(16+4/(R+1))/(4R^4)<1/(2R^4)$ by integral comparison.

For $M=(2R+1)(2R+2)$ horizontal edges, use the integer
accumulators \texttt{gain} and \texttt{err} in the cited script
before its final division by the old curvature bound $.72$.
They sum the differences of separately floored scaled cosines
and the squares of the absolute scaled residuals enlarged by
$4096$, respectively. Check by cross multiplication that
\[
 \frac{4(\texttt{gain}\pm6M)}B\in
 (.0629198068887,.0629198068888),\qquad
 \frac{2\,\texttt{err}}{B^2}+\frac1{2R^4}<1.22\cdot10^{-11}.
\]
These enclose $G_0$ and bound the squared norm in \eqref{cert},
which gives the stated interval. With Park's candidate estimate
this also proves the assertion about $a_d$.\hfill$\square$

\medskip
\end{document}